\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\EE}{\mathbf{E}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\eps}{\varepsilon}

\title[Minimality, a zero-one law, and Dekking's conjecture]{Minimality, a zero-one law, and Dekking's conjecture\\ on the Kolakoski sequence}
\author{Johnny Paglino}

\date{January 2027}

\begin{document}

\begin{abstract}
Dekking conjectured that the Kolakoski sequence contains every smooth word, and that the space $X$ of
two-sided smooth sequences over $\{1,2\}$ is minimal. We say what would prove these open conjectures.
(1)~$X$ is minimal if and only if every minimal subsystem is closed under exchange of the two letters;
equivalently, none has the continuous eigenvalue $-1$. (2)~Expand a letter repeatedly, and let $\Gamma$ be
the density of pairs of consecutive levels at which, along the best path, blocks recur at the other parity, for the worst
choice of the letters. Then $\Gamma$ is $0$ or $1$, so any positive lower bound would give $\Gamma=1$. It is $1$ exactly when every measure invariant under the run-length derivative lives on dense
orbits. Minimality implies $\Gamma=1$, which implies the conjecture on words. (3)~One explicit word
per scale suffices to test this. (4)~If a minimal subsystem and its derivative both lack the
eigenvalue $-1$, any two smooth words can be joined. The zero-one law is
unconditional; the rest are reformulations and conditional statements. We prove none of the conjectures.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
The Kolakoski sequence
\[
  K=\w{1221121221221121122}\ldots
\]
is the sequence over $\{1,2\}$ that starts with $1$ and equals the sequence of its own run
lengths~\cite{Kolakoski}. A \emph{run} is a maximal block of equal letters. Dekking~\cite{Dekking} studied $K$
through a larger object. Call a two-sided sequence $x\in\{1,2\}^{\Z}$ \emph{smooth} if all its runs have length
$1$ or $2$, the same holds for the sequence $\Delta x$ of its run lengths, and so on for ever. In $\Delta x$ the
run that contains position $0$ gets index $0$. Let $X$ be the set of smooth sequences. It is compact and
invariant under the shift $S$, $(Sx)_i=x_{i+1}$, and $\Delta$ maps $X$ into $X$. We call $\Delta$ the
\emph{derivative}.

A finite word is \emph{smooth} if it is a factor of some $x\in X$. There is an equivalent definition by
a finite derivative, which we recall in Section~\ref{sec:tools}. All factors of $K$ are smooth. Dekking conjectured the
following~\cite{Dekking}.
\begin{itemize}
\item[(D)] Every smooth word is a factor of $K$.
\item[(M)] $X$ is minimal: every $S$-orbit is dense in $X$.
\end{itemize}
Clearly (M) implies (D). Both are open, and so is the weaker question of F\'edou and Fici
\cite[Problem~1]{FF} whether for all smooth $u$ and $v$ there is a word $w$ such that $uwv$ is smooth.
Mitchell, Walton and Whittaker~\cite{MWW1} call minimality of $X$ ``a crucial barrier''.

This paper asks what exactly would prove (M) and (D). In all our answers the obstruction is
\emph{parity}: a word that, in some sequence, is seen only at positions of one parity. The reason is simple. Consecutive runs have
different letters. So if a word $v$ occurs in $\Delta x$ at two positions of different parity, then $x$ contains
the expansion of $v$ and also the same word with the letters $1$ and $2$ exchanged. If this happens for all words at all
levels, every smooth word must appear.

\subsection{Results}
Let $C$ denote the exchange $1\leftrightarrow2$, for words and sequences. Orbits are two-sided:
the orbit of $x$ is $\{S^nx:n\in\Z\}$. A \emph{subsystem} is a nonempty closed set $Y\subseteq X$ with $SY=Y$; then $\Delta Y$ is a
subsystem too. Let $\cL(Y)$ be the set of factors of
the points of $Y$. We say that $Y$ \emph{has the eigenvalue $-1$} if there is a continuous function
$\beta\colon Y\to\Z/2\Z$ with $\beta(Sy)=\beta(y)+1$ for all $y\in Y$. Then $(-1)^\beta$ is a continuous
eigenfunction of $S$ with eigenvalue $-1$.

\begin{theorem}\label{thm:min}
The following are equivalent.
\begin{itemize}
\item[\textup{(i)}] $X$ is minimal.
\item[\textup{(ii)}] $CN=N$ for every minimal subsystem $N$ of $X$.
\item[\textup{(iii)}] No minimal subsystem of $X$ has the eigenvalue $-1$.
\end{itemize}
\end{theorem}

Theorem~\ref{thm:min} is a reformulation. It does not bring minimality closer, but it says where a
counterexample must be looked for: if $X$ is not minimal, some minimal subsystem sees the parity of positions
through a finite window. Most of its content is contained in results of~\cite{MWW2}; see
Section~\ref{sec:earlier}.

\medskip
For the second result we expand single letters. For a word $v$ and a colour $a\in\{1,2\}$ let $E_a(v)$ be the word
with runs of lengths $v_1,v_2,\ldots$ and letters $a,\ov a,a,\ldots$, where $\ov a=3-a$. Given an infinite string $t=t_0t_1\ldots$ over $\{1,2\}$, put
\begin{equation}\label{eq:rows}
  W_0(t)=\w2,\qquad W_{j+1}(t)=E_{t_j}(W_j(t)).
\end{equation}
We call $W_j(t)$ the \emph{row} $j$, and number its positions from $0$. Each position $i$ of row $j$ has one or two children in row $j+1$: the
positions of the run produced by the letter at $i$. A \emph{path} $(i_j)_{j\ge0}$ in $t$ starts at $i_0=0$, and $i_{j+1}$ is a
child of $i_j$. Fix a radius $M\ge1$. The path is \emph{hit} at level $j$ if the block of row $j$ on the positions
$i_j-M,\ldots,i_j+M$ fits in the row and is equal to the block on $p-M,\ldots,p+M$ for some $p$ with $p\not\equiv i_j\pmod 2$.
Let $S_M$ be the number of $j$ with $0\le j\le n-2$ such that the path is hit at both levels $j$ and $j+1$, and put
\begin{equation}\label{eq:Gamma}
  C_M(n)=\min_{t}\ \max_{\text{paths}}\ S_M ,\qquad
  \Gamma=\lim_{M\to\infty}\ \limsup_{n\to\infty}\ \frac{C_M(n)}{n}.
\end{equation}
The outer limit exists, because $C_M(n)$ does not increase with $M$. So $\Gamma\in[0,1]$ is the density of opposite-parity repeats, in
two levels in a row, along the best path, that is guaranteed for the worst choice of the colours $t$.

A \emph{$\Delta$-invariant law} is a Borel probability measure on $X$ that is invariant under $\Delta$.

\begin{theorem}[Zero-one law]\label{thm:zeroone}
\begin{itemize}
\item[\textup{(a)}] Suppose that every $\Delta$-invariant law gives measure $1$ to the set of points of $X$ with dense
$S$-orbit. Then $C_M(n)\ge n-o(n)$ for every $M$, and $\Gamma=1$.
\item[\textup{(b)}] Otherwise there is one infinite string $t$, the same for all $M$, such that the maximum of
$S_M$ over the paths in $t$ satisfies
\[
  \lim_{M\to\infty}\ \limsup_{n\to\infty}\ \frac1n\max_{\text{paths}}S_M=0 .
\]
In particular $\Gamma=0$.
\end{itemize}
\end{theorem}

\begin{corollary}\label{cor:chain}
We have
\[
  X\text{ minimal}\ \Longrightarrow\ \Gamma=1\ \Longrightarrow\
  \bigl(\text{no subsystem }Y\ne X\text{ has }\Delta Y\subseteq Y\bigr)\ \Longrightarrow\ \textup{(D)}.
\]
If $\Gamma=1$, then moreover $X$ has a dense orbit, and every $x\in X$ with $\Delta^px=x$ for some $p\ge1$ contains every smooth word.
\end{corollary}

We do not know whether any of the three implications can be reversed, or whether $\Gamma$ is $0$ or $1$. So a proof
of (D) through $\Gamma$ must prove a statement that may be stronger than (D). On the other hand,
by the zero-one law it is enough to show that $\Gamma$ is positive.

\medskip
The third result removes the paths and the radius. We define one word $U_h$ for each $h\ge0$, with a marked letter.
Let $\tau=\tau_0\tau_1\ldots$ be the concatenation of all words over $\{1,2\}$, by length and then in
lexicographic order:
$\tau=\w1\,\w2\,\w{11}\,\w{12}\,\w{21}\,\w{22}\,\w{111}\ldots$ Let $U_0=\w2$, with this letter marked. Given $U_j$,
take the expansion $E_a(U_j)$ with the colour $a$ for which the run produced by the marked letter has colour
$\tau_j$. Put one letter before it and one letter after it, each different from its neighbour. This is $U_{j+1}$; its marked
letter is the first letter of the run just mentioned. Thus, with the marked letter underlined,
\[
  U_1=\w{2\underline{1}12},\qquad U_2=\w{211\underline{2}1221},\qquad U_3=\w{12212\underline{1}12112212},
\]
and the lengths are $1,4,8,14,23,36,55,84,129,\ldots$ For a word $U$ let
\begin{equation}\label{eq:d}
  b_U(n)=\min_t\#\{0\le j<n: U\text{ is a factor of }W_j(t)\},\qquad d(U)=\lim_{n\to\infty}\frac{b_U(n)}n .
\end{equation}
The limit exists by Lemma~\ref{lem:variational}.

\begin{theorem}[One marker per scale]\label{thm:markers}
The words $U_h$ are smooth, $d(U_0)\ge d(U_1)\ge\cdots$, and $\Gamma=\lim_{h}d(U_h)$. Let $0<\theta<1$. Then $\Gamma=1$ if
and only if for arbitrarily large $h$ there is an $H\ge2$ such that
\begin{equation}\label{eq:test}
  \#\{0\le j<H: U_h\text{ is a factor of }W_j(t)\}\ \ge\ \theta H\qquad\text{for every string }t .
\end{equation}
In particular, \eqref{eq:test} with $\theta=\frac12$, for arbitrarily large $h$, implies \textup{(D)}.
\end{theorem}

For given $h$ and $H$, condition~\eqref{eq:test} is a finite statement, because only $t_0,\ldots,t_{H-2}$ matter.

\medskip
The main step in the proof of Theorem~\ref{thm:zeroone} says that two consecutive levels without a parity
obstruction force all later levels to have none (Lemma~\ref{lem:prop}). For minimal subsystems it gives one more
result, on the question of F\'edou and Fici.

\begin{theorem}\label{thm:join}
Suppose that $X$ has a minimal subsystem $N$ such that neither $N$ nor $\Delta N$ has the eigenvalue $-1$. Then
for any two smooth words $u$ and $v$ there is a word $w$ such that $uwv$ is smooth, and $X$ is topologically transitive.
\end{theorem}

The two conclusions are equivalent, as noted in \cite{MWW1,MWW2}.

If $X$ is minimal, then $N=X$ satisfies the hypothesis, by Theorem~\ref{thm:min}. Without
such an assumption we know no $N$ that does.

\subsection{What this does not give}
Nothing here proves (D), (M) or the joining of smooth words, and nothing here is evidence for or against them. The results
say nothing on the frequency of the letters in $K$. Theorems~\ref{thm:min} to~\ref{thm:markers} compare conditions that are all open.

The sum $1+2$ is odd, and this is used, in Lemma~\ref{lem:prop}. Over other alphabets the conditions can
fail. Over $\{1,3\}$ every smooth sequence is uniformly recurrent, but some do not
contain the smooth word $33$ \cite[Theorem~8.1.5, Example~7.1.7]{Henry}. Over $\{1,8n\}$, where the sum is odd, the space of smooth
sequences is not minimal~\cite{Mixed,MWW2}; for odd $n$ it is topologically transitive~\cite[Theorem~C]{MWW2}. So
the conclusion of Theorem~\ref{thm:join} is in general weaker than minimality.

\subsection{Earlier work}\label{sec:earlier}
\emph{Exchange of letters.} Dekking proved that (D) holds if and only if the set of factors of $K$ is closed under
$C$; see \cite[Proposition~5.2]{CH1}. Theorem~\ref{thm:min} is the analogue for minimal subsystems. Cassaigne and Henry
showed that if $K$ is uniformly recurrent and (D) fails, then $K$ is morphic \cite[Theorem~1.40]{CH1}; the proof starts from a word that
occurs in $K$ at positions of one parity only. A related statement over $\{1,b\}$ with $b$ even, with ``$X$ is not minimal'' in place
of ``(D) fails'', is \cite[Theorem~7.1]{MWW2}. They conjecture that over a mixed alphabet every smooth
sequence contains all smooth words \cite[Conjecture~1.16]{CH1}; over $\{1,2\}$ this would imply (M). It is false over $\{1,8n\}$
\cite{Mixed,MWW2} and open over $\{1,2\}$.

\emph{Lifting both parities.} The step ``if the derivative of $u$ occurs at both parities in $\Delta x$, then $u$ and
$Cu$ occur in $x$'' is Lemma~8.2.2 in Henry's thesis~\cite{Henry}, for one-sided sequences. Henry also uses it in an induction on
the length of words, as we do in the proof of Theorem~\ref{thm:min}.

\emph{The full Kolakoski shift.} Mitchell, Walton and Whittaker proved that $X$ is chain mixing and has no nontrivial finite factor, and that
if $X$ is minimal for $S$ then it is minimal for every power of $S$ \cite[Theorem~A, Corollary~D]{MWW1}. This contains
the fact that a minimal $X$ does not have the eigenvalue $-1$, which is part of (i)$\Rightarrow$(iii).

\emph{The paper \cite{MWW2}.} In a preprint of 30 December 2026 on the alphabets $\{1,8n\}$ the same authors prove general statements that also
apply to $\{1,2\}$. Proposition~2.4 there says that $\Delta$ maps the minimal subsystems onto the minimal
subsystems, and that a minimal $N$ satisfies $CN=N$ if and only if $\Delta N$ is minimal for $S^2$. The latter means that $\Delta N$ does not have
the eigenvalue $-1$. So that proposition contains (ii)$\Leftrightarrow$(iii) of Theorem~\ref{thm:min}. Proposition~2.8 there says that the union
of the minimal subsystems $L$ with $\Delta^kL=N$ tends to $X$ as $k\to\infty$, uniformly in $N$. If (ii) holds, this union is a single subsystem,
and (i) follows in a few lines. The equivalence with minimality of $X$ is not stated in~\cite{MWW2}; the argument appears there for the orbit
closure of $K$ (Lemma~7.2). Nothing in~\cite{MWW2} corresponds to Theorems~\ref{thm:zeroone} and~\ref{thm:markers}. Theorem~\ref{thm:join} is close to
\cite[Theorem~C]{MWW2}, which says that $X$ is topologically transitive over $\{1,8n\}$ for odd $n$. The proof there has two steps. The first finds a minimal
subsystem that satisfies the hypothesis of Theorem~\ref{thm:join}; this is special to these alphabets. The second (Lemma~6.2 and
Proposition~2.8) passes to the lifts, and it is the argument that we need for $\{1,2\}$. We state its result for $\{1,2\}$ as a conditional
theorem, and we need the step also for subsystems that are not minimal.

\emph{Our notes.} Theorem~\ref{thm:min} with (i)$\Leftrightarrow$(iii), and Theorems~\ref{thm:zeroone} and~\ref{thm:markers}, have been public since 21 December 2026,
and condition (ii) since 23 December 2026 \cite{Note}; see Section~\ref{sec:avail}. Theorem~\ref{thm:join} was not in
these notes. For ergodic measures in place of subsystems, the statement of Lemma~\ref{lem:prop} is Lemma~2.3 of~\cite{Gap}, public since
18 December 2026. As far as we know, our work and that of Mitchell, Walton and Whittaker are independent.

To our knowledge, Theorems~\ref{thm:zeroone} and~\ref{thm:markers}, and the statements of Theorems~\ref{thm:min}
and~\ref{thm:join}, are new, with the limits just described.

\subsection{Idea of the proofs}\label{sec:idea}
Section~\ref{sec:tools} turns the remark on parity into one lemma: a transitive subsystem is closed under $C$ exactly when
no word is tied to one parity in its derivative. This gives Theorem~\ref{thm:min} by induction on the length of words.
Section~\ref{sec:prop} has the lemma on two consecutive levels, and Theorem~\ref{thm:join}.

For the zero-one law, suppose that some $\Delta$-invariant law charges points without dense orbit. Among all $\Delta$-invariant laws we choose one,
$\mu$, for which the orbit closures are smallest on average. Take a random sequence of points $x_i$ with $\Delta x_{i+1}=x_i$ and law $\mu$ at each level, and let $Y_i$ be the orbit closure
of $x_i$. Since $\mu$ is smallest, every other sequence of points $z_i\in Y_i$ with $\Delta z_{i+1}=z_i$ must
see almost all of $Y_i$ in a window of fixed size, at most levels (Lemma~\ref{lem:window}). Of two consecutive levels at least one
has $CY_i\ne Y_i$, by Lemma~\ref{lem:prop}. At such a level the window of $z_i$ shows that the colours could not
have been exchanged, and this excludes a hit. So two hits in a row are rare. The same fact bounds the
number of colour strings that the system admits, and this gives Theorem~\ref{thm:markers}.

\section{Expansion, derivative and parity}\label{sec:tools}

\subsection{Expansion}
For $z\in X$ and $a\in\{1,2\}$ let $E_az$ be the two-sided sequence with runs of lengths $z_i$, $i\in\Z$, in which the run of
length $z_0$ starts at position $0$ and has the letter $a$. We use the following facts all the time. They follow directly
from the definition.
\begin{itemize}
\item[(E1)] $E_az\in X$, and $C E_az=E_{\ov a}z$. Also $\Delta(S^sE_az)=z$ for $0\le s<z_0$. Conversely, if $\Delta x=z$, then $x=S^sE_az$ with $a=x_0$ and some
$0\le s<z_0$.
\item[(E2)] The letter $z_i$ produces the $i$-th run of $E_az$. This run has letter $a$ for even $i$ and $\ov a$ for odd $i$. So a factor
$v$ of $z$ that starts at position $i$ produces a factor $E_a(v)$ or $E_{\ov a}(v)=CE_a(v)$ of $E_az$, according to
the parity of $i$.
\item[(E3)] $\Delta(S^mx)=S^k\Delta x$, where $k$ is the index of the run of $x$ that contains position $m$.
\end{itemize}
By (E1), $\Delta\colon X\to X$ is onto. It is continuous. By (E3) it maps the $S$-orbit of $x$ onto the $S$-orbit of $\Delta x$. So if
$\cO(x)$ denotes the orbit closure of $x$, then $\Delta\cO(x)=\cO(\Delta x)$, and $\Delta Y$ is a subsystem if $Y$ is one. Also $\Delta Cx=\Delta x$.

We call a subsystem $Y$ \emph{transitive} if $Y=\cO(x)$ for some $x$. Then $\cL(Y)=\cL(x)$ and:
\begin{itemize}
\item[(T)] any two words of $\cL(Y)$ are factors of one word of $\cL(Y)$.
\end{itemize}
If $Y$ is transitive, so is $\Delta Y$. Minimal subsystems are transitive.

Let $Y,Y'$ be subsystems with $\Delta Y'=Y$, and let $z\in Y$. By (E1) at least one of $E_1z,E_2z$ is in $Y'$. If
$CY'=Y'$, both are:
\begin{equation}\label{eq:both}
  CY'=Y',\ z\in\Delta Y'\ \Longrightarrow\ E_1z,E_2z\in Y'.
\end{equation}

\subsection{Smooth words}
Let $u$ be a finite word with runs of lengths $r_1,\ldots,r_m\in\{1,2\}$. Dekking's finite derivative $D(u)$ is the word
$r_1\ldots r_m$ without $r_1$ if $r_1=1$ and without $r_m$ if $r_m=1$ (for $m=1$: $D(\w{11})=D(\w{22})=\w2$, and $D(\w1)=D(\w2)$ is empty;
$D$ of the empty word is empty). If $u$ has a run longer than $2$, $D(u)$ is not
defined. The words with empty derivative are the empty word and $\w1,\w2,\w{12},\w{21}$. We have $|D(u)|<|u|$ if $u$ is not empty.

\begin{lemma}\label{lem:smooth}
\begin{itemize}
\item[\textup{(a)}] If $u$ is a factor of $x\in X$, then $D(u)$ is a factor of $\Delta x$.
\item[\textup{(b)}] Every $x\in X$ contains $\w1,\w2,\w{12}$ and $\w{21}$.
\item[\textup{(c)}] Let $D(u)=v$ be defined and not empty, and let $v$ be a factor of $z\in X$. Then $u$ is a factor of $E_1z$ or of $E_2z$.
\item[\textup{(d)}] A word $u$ is in $\cL(X)$ if and only if $D^k(u)$ is defined for every $k\ge1$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Every run of $u$ that is kept in $D(u)$ is a complete run of $x$: inner runs are complete, and an outer run of length $2$ is complete
because $x$ has no longer runs.
(b) The runs of $x$ are finite, so both letters occur, and each is followed by the other somewhere.
(c) Let $\gamma$ be the letter of the first run of $u$ that is kept. Let $v$ occur in $z$ at position $i$. By (E2) there is a colour $a$ for which the $i$-th run
of $E_az$ has letter $\gamma$. Then the runs $i,\ldots,i+|v|-1$ of $E_az$ spell the kept part of $u$. An outer run of $u$ that was deleted is one letter, different from its neighbour. In $E_az$ the
neighbouring letter is also different. So $u$ occurs in $E_az$.
(d) If $u\in\cL(X)$, then all $D^k(u)$ are defined, by (a). For the converse we use induction on $|u|$. If $D(u)$ is empty, use (b); note that $X$ is not empty by Lemma~\ref{lem:K}. Otherwise $D(u)$ is shorter and in
$\cL(X)$ by induction, and we use (c).
\end{proof}

Thus our smooth words are the smooth words in Dekking's sense (see also \cite[Theorem~1.30]{CH1} and \cite[Lemma~2.3]{MWW1}).

Let $X_K$ be the set of two-sided sequences all of whose factors are factors of $K$.

\begin{lemma}\label{lem:K}
$X_K$ is a subsystem of $X$, and $\Delta X_K\subseteq X_K$. If $X_K=X$, then \textup{(D)} holds.
\end{lemma}

\begin{proof}
$X_K$ is closed and $S$-invariant, and it is not empty by compactness. Let $x\in X_K$. Its runs have length at most $2$, since this is true for $K$. Take
finitely many consecutive complete runs of $x$, together with the letter before and the letter after them. This word occurs in $K$. There the runs are again complete, so their lengths are consecutive
letters of $K$. Hence every factor of $\Delta x$ is a factor of $K$, and $\Delta x\in X_K$. So $\Delta$ can be applied for ever, and $x\in X$.
If $X_K=X$, then every smooth word is in $\cL(X_K)$, so it is a factor of $K$.
\end{proof}

\subsection{Words tied to one parity}
\begin{definition}
Let $Y$ be a subsystem. A word $B\in\cL(Y)$ is \emph{pinned} in $Y$ if no word of $\cL(Y)$ contains $B$ at two
positions of different parity.
\end{definition}

\begin{lemma}\label{lem:exchange}
Let $Y'$ be a transitive subsystem and $Y=\Delta Y'$. Then $CY'=Y'$ if and only if no word is pinned in $Y$.
\end{lemma}

\begin{proof}
Suppose $CY'=Y'$, and let $B\in\cL(Y)$. Then $\alpha B\omega\in\cL(Y)$ for some letters $\alpha,\omega$. By~\eqref{eq:both} both
$G=E_1(\alpha B\omega)$ and $CG$ are in $\cL(Y')$. By (T) one point $x\in Y'$ contains both. In each of these two
occurrences the runs that come from $B$ are complete runs of $x$. So $B$ occurs in $\Delta x$ at two positions, and the first
runs of $B$ at these positions have different letters. Since the letters of the runs of $x$ alternate, the two positions
have different parity. So $B$ is not pinned in $Y$.

Now suppose that no word is pinned in $Y$, and let $w\in\cL(Y')$. There is a word $B\in\cL(Y)$ such that $w$ is a factor of $E_1(B)$ or of
$E_2(B)$. Some $V\in\cL(Y)$ contains $B$ at two positions of different parity. Take $y\in Y$ that contains $V$, and $a$ with $E_ay\in Y'$.
By (E2), $E_ay$ contains both $E_1(B)$ and $E_2(B)=CE_1(B)$. So $w$ and $Cw$ are in $\cL(Y')$. Hence $CY'\subseteq Y'$, and $CY'=Y'$.
\end{proof}

\begin{lemma}\label{lem:minimal}
\begin{itemize}
\item[\textup{(a)}] If $N$ is a minimal subsystem, then $\Delta N$ is minimal, and there is a minimal $N'$ with
$\Delta N'=N$.
\item[\textup{(b)}] A minimal subsystem $N$ has the eigenvalue $-1$ if and only if some word is pinned in $N$.
\item[\textup{(c)}] Let $N$ be a minimal subsystem. Then $CN=N$ if and only if $\Delta N$ does not have the eigenvalue $-1$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) $\Delta N$ is the orbit closure of each of its points, because $\Delta\cO(x)=\cO(\Delta x)$. Next, take $z\in N$, and a minimal subsystem $N'\subseteq\cO(E_1z)$. Then $\Delta N'\subseteq\cO(z)=N$, so
$\Delta N'=N$.
(b) Let $\beta$ be as in the definition of the eigenvalue $-1$. As $\beta$ is continuous and $N$ is compact, $\beta(z)$ depends only on $B=z_{-r}\ldots z_r$ for some fixed $r$. Since $\beta(S^jz)=\beta(z)+j$, a word $B$
of length $2r+1$ occurs in a point of $N$ at positions of one parity only. So it is pinned.
Conversely, let $B$ be pinned in $N$. In each $z\in N$ it occurs, with gaps bounded by some $G$ that does not depend on $z$, and all its positions in $z$ have the same
parity $\beta(z)$. This parity is determined by $z_0\ldots z_{G+|B|}$, so $\beta$ is continuous. Clearly
$\beta(Sz)=\beta(z)+1$.
(c) Combine (b) for $\Delta N$ with Lemma~\ref{lem:exchange} for $Y'=N$.
\end{proof}

Part (a) and, with $S^2$ in place of the eigenvalue, part (c) are in~\cite[Proposition~2.4]{MWW2}.

\subsection{Proof of Theorem~\ref{thm:min}}
(i)$\Rightarrow$(ii): If $X$ is minimal, $N=X$ is the only minimal subsystem, and $CX=X$.

(ii)$\Rightarrow$(iii): Let $N$ be minimal. By Lemma~\ref{lem:minimal}(a) there is a minimal $N'$ with $\Delta N'=N$. By (ii), $CN'=N'$. By Lemma~\ref{lem:minimal}(c), $N$ does not have the
eigenvalue $-1$.

(iii)$\Rightarrow$(i): We show by induction on $|u|$ that every smooth word $u$ is in $\cL(N)$ for every minimal $N$. Then every orbit closure contains all
smooth words, so it is $X$. If $D(u)$ is empty, use Lemma~\ref{lem:smooth}(b). Otherwise $v=D(u)$ is a shorter smooth word, and $\Delta N$ is minimal, so some
$z\in\Delta N$ contains $v$. By (iii) and Lemma~\ref{lem:minimal}(c), $CN=N$. By~\eqref{eq:both}, $E_1z$ and $E_2z$ are in $N$. By
Lemma~\ref{lem:smooth}(c) one of them contains $u$. \qed

\section{Two levels in a row}\label{sec:prop}

\begin{lemma}\label{lem:prop}
Let $Y_1,Y_2,Y_3$ be transitive subsystems of $X$ with $\Delta Y_2=Y_1$ and $\Delta Y_3=Y_2$. If $CY_1=Y_1$ and
$CY_2=Y_2$, then $CY_3=Y_3$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exchange} we must show that no $B\in\cL(Y_2)$ is pinned in $Y_2$.

\emph{Step 1: a word $V$.} There is $V_1\in\cL(Y_1)$ such that $B$ is a factor of $E_1(V_1)$ or of $E_2(V_1)$. Since $CY_1=Y_1$, also $CV_1\in\cL(Y_1)$. By (T) there is
$V\in\cL(Y_1)$ that contains both $V_1$ and $CV_1$. Then $V$ and $CV$ both contain $V_1$. Hence, by (E2), each of $E_1(V)$ and $E_1(CV)$ contains
$B$ or $CB$.

\emph{Step 2: two distances.} Since $CY_2=Y_2$, the word $V$ is not pinned in $Y_1$, by Lemma~\ref{lem:exchange}. So there is a word $Q\in\cL(Y_1)$ that begins with $V$ and contains $V$
also at an odd position $p$. Let $s=Q_0+\cdots+Q_{p-1}$ be the sum of its first $p$ letters. In $E_1(Q)$ the first $V$ produces $E_1(V)$ at position $0$, and the second $V$ produces $E_2(V)=CE_1(V)$ at position $s$. So $E_1(Q)$ contains $B$ and $CB$ at two positions whose difference is $\pm s$.
The word $CQ$ is in $\cL(Y_1)$ as well. The sum of its first $p$ letters is $s'=3p-s$. So $E_1(CQ)$ contains $B$ and $CB$ at two positions whose difference is $\pm s'$. By~\eqref{eq:both}, $E_1(Q)$ and $E_1(CQ)$ are in $\cL(Y_2)$.

\emph{Step 3: parity.} Since $p$ is odd, $s+s'=3p$ is odd. So one of $s,s'$ is even and the other is odd. By (T) a word $P\in\cL(Y_2)$ contains both $E_1(Q)$ and
$E_1(CQ)$. In $P$ we find $B$ at $b$ and $CB$ at $c$ with $b-c$ even, and $B$ at $b'$ and $CB$ at $c'$ with $b'-c'$ odd. So either $b-b'$ or $c-c'$ is odd. In the
first case $P$ contains $B$ at both parities. In the second case $CP$ does, and $CP\in\cL(Y_2)$ because $CY_2=Y_2$. So $B$ is not pinned in $Y_2$.
\end{proof}

For minimal subsystems this is the induction step of \cite[Lemma~6.2]{MWW2}, which is written there for special subsystems over $\{1,8n\}$. For ergodic measures it is
\cite[Lemma~2.3]{Gap}, with another proof.

\begin{lemma}\label{lem:allfree}
Let $(Y_i)_{i\ge1}$ be subsystems with $\Delta Y_{i+1}=Y_i$ and $CY_{i}=Y_{i}$ for all $i$. Then every smooth word $u$ is in $\cL(Y_i)$ for all $i\ge\max(1,|u|)$.
\end{lemma}

\begin{proof}
We use induction on $|u|$. If $D(u)$ is empty, use Lemma~\ref{lem:smooth}(b). Otherwise $i\ge|u|\ge2$ and $v=D(u)$ is shorter, so $v$ is in $\cL(Y_{i-1})$ by induction. Let $z\in Y_{i-1}$ contain $v$.
By~\eqref{eq:both}, $E_1z$ and $E_2z$ are in $Y_i$, and one of them contains $u$ by Lemma~\ref{lem:smooth}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:join}]
Put $N_1=N$. By Lemma~\ref{lem:minimal}(a) there are minimal $N_2,N_3,\ldots$ with $\Delta N_{i+1}=N_i$. Since $\Delta N$ and $N$ do not have the eigenvalue $-1$,
Lemma~\ref{lem:minimal}(c) gives $CN_1=N_1$ and $CN_2=N_2$. By Lemma~\ref{lem:prop} and induction, $CN_i=N_i$ for all $i$. Given smooth words $u,v$, both are in $\cL(N_i)$ for
some $i$, by Lemma~\ref{lem:allfree}. In a point of the minimal set $N_i$ each of them occurs infinitely often to the right. So some
$uwv$ is in $\cL(N_i)$, and it is smooth.

Topological transitivity of $X$ means: for nonempty open sets $O,O'\subseteq X$ there is $n\ge0$ with $S^nO\cap O'\neq\emptyset$. We may take for $O$ and $O'$ the sets of points that have
given smooth words $u$ and $v$ at given positions. In a point of $N_i$, with $u,v\in\cL(N_i)$, take an occurrence of $u$ and an occurrence of $v$ far enough to the right of it.
\end{proof}

\section{Rows and invariant laws}\label{sec:rows}

Let $\cM$ be the set of $\Delta$-invariant laws on $X$. It is not empty, convex, and compact in the weak-$*$ topology. For a word $U$ let
\[
  X_U=\{x\in X: U\in\cL(x)\}.
\]
This set is open and $S$-invariant. For $R\ge0$ the set of points $x$ for which $U$ is a factor of the window $x[-R,R]=x_{-R}\ldots x_R$ is closed and open, and
these sets increase to $X_U$ as $R\to\infty$.

\subsection{Rows inside points}\label{sec:inside}
Fix a string $t$. Choose $z_0\in X$ with letter $2$ at position $0$, and put $z_{j+1}=E_{t_j}z_j$. Then
\begin{equation}\label{eq:inside}
  W_j(t)\ \text{is the word at the positions } 0,\ldots,|W_j(t)|-1\text{ of }z_j .
\end{equation}
Let $(i_j)$ be a path in $t$ and put $y_j=S^{i_j}z_j$. Position $i_{j+1}$ of $z_{j+1}$ lies in the run with index $i_j$. So $\Delta y_{j+1}=y_j$, by (E3).

Conversely, let $x_0,x_1,\ldots$ be points of $X$ with $\Delta x_{j+1}=x_j$. Mark a letter $2$ in $x_0$; there is one. By (E1) and (E2) there is a string $t$ such that
the letters of $x_j$ that come from the marked letter form the word $W_j(t)$, for every $j$. So
\begin{equation}\label{eq:converse}
  W_j(t)\in\cL(x_j)\qquad\text{for all }j.
\end{equation}

\emph{Growth.} Among three consecutive letters of a smooth word there is a $2$. So an expansion of a smooth word of length $\ell$ has length at least $\ell+\lfloor\ell/3\rfloor$. Row $2$ contains both letters, so row $3$ has at
least $3$ letters, and rows $4,5,6,7$ have at least $4,5,6,8$ letters. So position $3$ of row $7$ exists, with at least $3$ letters on the left and $4$ on the right. Let $(i_j)$ be a path with
$i_7=3$. The letters to the left of $i_j$ in row $j$ produce letters to the left of $i_{j+1}$, and the same is true on the right. So
\begin{equation}\label{eq:margin}
  \text{for }j\ge7\text{ there are at least }j-4\text{ letters of row }j\text{ on each side of }i_j .
\end{equation}

\subsection{The worst density as a minimum over laws}
\begin{lemma}\label{lem:variational}
Let $U$ be a nonempty word. The limit $d(U)$ in~\eqref{eq:d} exists, $d(U)=\sup_{n\ge2}b_U(n)/n$, and
\[
  d(U)=\min_{\mu\in\cM}\mu(X_U).
\]
\end{lemma}

\begin{proof}
Let $n\ge2$ and $m\ge1$. Row $n$ of a string $t$ contains a letter $2$. The letters that come from it in the rows $n,n+1,\ldots$ form the rows $0,1,\ldots$ of some other string. So at least $b_U(m)$ of the rows
$n,\ldots,n+m-1$ of $t$ contain $U$, and $b_U(n+m)\ge b_U(n)+b_U(m)$. Hence, for fixed $H\ge2$, $b_U(n)\ge\lfloor n/H\rfloor\,b_U(H)$. So $\liminf_n b_U(n)/n\ge b_U(H)/H$ for every $H\ge2$, and
the limit exists and is the supremum.

Let $\mu\in\cM$. Take a random point $x$ with law $\mu$ and put $x_j=\Delta^{n-1-j}x$ for $0\le j<n$. Each $x_j$ has law $\mu$, and $\Delta x_{j+1}=x_j$. By~\eqref{eq:converse},
$b_U(n)\le\#\{0\le j<n:x_j\in X_U\}$. Taking expectations gives $b_U(n)\le n\mu(X_U)$, so $d(U)\le\mu(X_U)$.

It remains to find $\mu\in\cM$ with $\mu(X_U)\le d(U)$. For $n>7$ let $t$ be a string that attains $b_U(n)$. Take a path in $t$ with $i_7=3$ and the points $y_0,\ldots,y_{n-1}$ of Section~\ref{sec:inside}. Let $\lambda_n$ be the
measure with mass $1/n$ at each $y_j$, $0\le j<n$. Since $\Delta y_{j+1}=y_j$, the measures $\Delta_*\lambda_n$ and $\lambda_n$ differ by at most $2/n$ on each set. So a weak-$*$ limit $\mu$ of a subsequence is in $\cM$. Fix $R$. For
$j\ge R+7$ the window $y_j[-R,R]$ is inside row $j$, by~\eqref{eq:margin}. So
\[
  \lambda_n\{x:U\text{ is a factor of }x[-R,R]\}\le\tfrac1n\bigl(R+7+b_U(n)\bigr).
\]
The set on the left is closed and open. So its $\mu$-measure is at most $d(U)$. Let $R\to\infty$.
\end{proof}

\section{The smallest laws}\label{sec:smallest}

In this section we assume that the hypothesis of Theorem~\ref{thm:zeroone}(a) fails: some $\Delta$-invariant law gives positive measure to the points without dense
orbit. We now choose $\mu$. For $x\in X$ let
\[
  f(x)=\sum_{u\in\cL(x),\ u\ne\varnothing}8^{-|u|},
\]
where $\varnothing$ is the empty word. There are at most $2^s$ words of length $s$, so the sum is finite. If $\cL(x)\subsetneq\cL(x')$, then $f(x)<f(x')$. Let
$f_{\max}=\sum_{u\in\cL(X),\,u\ne\varnothing}8^{-|u|}$. Then $f(x)\le f_{\max}$ for all $x\in X$, with equality if and only if $x$ has
dense orbit. (We do not claim that such points exist.) We have $\int f\,d\mu=\sum_u8^{-|u|}\mu(X_u)$. The sets $X_u$ are open, so $\mu\mapsto\mu(X_u)$ and $\mu\mapsto\int f\,d\mu$ are lower
semicontinuous. Hence $\int f\,d\mu$ has a minimum on the compact set $\cM$. By the ergodic decomposition it is taken at an ergodic law \cite{Walters}. We fix such a law $\mu$. So
\begin{equation}\label{eq:minimal}
  \int f\,d\mu\le\int f\,d\lambda\quad\text{for all }\lambda\in\cM,\qquad\mu\text{ is ergodic for }\Delta .
\end{equation}
By assumption some $\lambda\in\cM$ has $\int f\,d\lambda<f_{\max}$. So $\int f\,d\mu<f_{\max}$, and the set of points with dense orbit does not have $\mu$-measure $1$. If $x$ has dense orbit then so has $\Delta x$, as
$\Delta X=X$. So this set is invariant up to $\mu$-measure $0$, and by ergodicity
\begin{equation}\label{eq:nodense}
  \mu\{x:x\text{ has dense orbit}\}=0 .
\end{equation}

\emph{Histories.} Let $(x_i)_{i\in\Z}$ be the natural extension of $(X,\Delta,\mu)$ \cite{Petersen}: a random two-sided sequence, with law $\PP$, such that $\Delta x_{i+1}=x_i$ for all $i$, each $x_i$ has law $\mu$, and $\PP$ is invariant and ergodic
under $(x_i)\mapsto(x_{i+1})$. We put $Y_i=\cO(x_i)$. These are transitive subsystems, and $\Delta Y_{i+1}=Y_i$. Call the index $i$ \emph{free} if $CY_i=Y_i$. All events below
are described by the countably many conditions ``$u\in\cL(x_i)$'', so they are measurable.

\begin{lemma}\label{lem:nofree}
Almost surely no two consecutive indices are free.
\end{lemma}

\begin{proof}
Let $F_i$ be the event that $i$ and $i+1$ are free. By Lemma~\ref{lem:prop}, $F_i\subseteq F_{i+1}$. Both have the same probability, so they are equal up to probability $0$. Hence $F_0$ is invariant under the shift of indices up to probability $0$, and
has probability $0$ or $1$. Suppose it is $1$. Then almost surely all indices are free. Lemma~\ref{lem:allfree}, applied to the
subsystems $Y_{k+1},Y_{k+2},\ldots$ with $k\to-\infty$, shows that $\cL(Y_0)$ contains all smooth words. So $x_0$ has dense orbit almost surely, against~\eqref{eq:nodense}.
\end{proof}

We call points $z_0,\ldots,z_{n-1}$ with $z_j\in Y_j$ and $\Delta z_{j+1}=z_j$ a \emph{thread} of length $n$ in the history.

\begin{lemma}\label{lem:window}
For almost every history the following holds. For every word $u$ and every $\eps>0$ there are $R$ and $n_0$ such that for all $n\ge n_0$ and every thread
of length $n$,
\[
  \#\{0\le j<n: u\in\cL(Y_j),\ u\text{ is not a factor of }z_j[-R,R]\}\le\eps n .
\]
\end{lemma}

\begin{proof}
By the ergodic theorem, for almost every history and for all words $u$ at the same time,
\begin{equation}\label{eq:birk}
  \frac1n\#\{0\le j<n:u\in\cL(Y_j)\}\ \longrightarrow\ \mu(X_u).
\end{equation}
Fix such a history, and suppose that the statement fails for $u$ and $\eps$. Then for every $k\ge1$ there are $n_k\ge k$ and a thread $z^k_0,\ldots,z^k_{n_k-1}$ for which more than $\eps n_k$ indices $j$ satisfy $u\in\cL(Y_j)$ while $u$ is
not a factor of $z^k_j[-k,k]$. Let $\lambda_k$ have mass $1/n_k$ at each $z^k_j$. As in the proof of Lemma~\ref{lem:variational}, a subsequence has a weak-$*$ limit $\lambda\in\cM$.

Let $w$ be any word and $R\ge0$. If $w$ is a factor of $z^k_j[-R,R]$, then $w\in\cL(Y_j)$. So by~\eqref{eq:birk}
\[
  \lambda\{x:w\text{ is a factor of }x[-R,R]\}\le\mu(X_w),\qquad\text{and so}\qquad\lambda(X_w)\le\mu(X_w).
\]
Hence $\int f\,d\lambda\le\int f\,d\mu$. By~\eqref{eq:minimal} there is equality, so $\lambda(X_w)=\mu(X_w)$ for every nonempty word $w$. But for $w=u$ and $k\ge R$ the number of $j$ such that $u$ is a factor of $z_j^k[-R,R]$ is smaller than
$\#\{0\le j<n_k:u\in\cL(Y_j)\}-\eps n_k$. So $\lambda(X_u)\le\mu(X_u)-\eps$, a contradiction.
\end{proof}

Let $R\ge0$. An index $j$ of a thread is an \emph{$R$-violation} if $j$ is not free and $C(z_j[-R,R])\in\cL(Y_j)$. If $R'\ge R$, every $R'$-violation is an $R$-violation.

\begin{lemma}\label{lem:violation}
For almost every history and every $\eps>0$ there are $R$ and $n_0$ such that every thread of length $n\ge n_0$ has at most $\eps n$ $R$-violations.
\end{lemma}

\begin{proof}
It is enough to treat $\eps=1/m$, $m\in\N$, so we may fix $\eps$. If $j$ is not free, there is a word $u\in\cL(Y_j)$ with $Cu\notin\cL(Y_j)$. So there is a finite set $F$ of words such that the event
\[
  \{\,0\text{ is not free, and no }u\in F\text{ satisfies }u\in\cL(Y_0),\ Cu\notin\cL(Y_0)\,\}
\]
has probability less than $\eps/3$. By the ergodic theorem, for large $n$ the corresponding statement about $j$ holds for at most $\eps n/2$ indices $0\le j<n$. Apply Lemma~\ref{lem:window} to each $u\in F$ with
$\eps/(2|F|)$, and let $R$ be the largest of the numbers obtained. Then, for large $n$, all but $\eps n$ of the indices $j$ that are not free have a word $u\in F$ that is a factor of $z_j[-R,R]$ and
satisfies $Cu\notin\cL(Y_j)$. Such a $j$ is not an $R$-violation.
\end{proof}

\section{Proof of the zero-one law}

\begin{proof}[Proof of Theorem~\ref{thm:zeroone}\textup{(a)}]
By assumption $\mu(X_U)=1$ for every $\mu\in\cM$ and every smooth word $U$. So $d(U)=1$ by Lemma~\ref{lem:variational}. This means: for each finite set of
smooth words, the number of rows $j<n$ in which one of them is missing is $o(n)$, uniformly over all strings $t$.

Fix $M$. For each smooth word $B$ of length $2M+1$ choose letters $\alpha,\omega$ such that $\alpha B\omega$ is smooth, and put $G_B=E_1(\alpha B\omega)$. The words $G_B$ and $CG_B$ are smooth, and there are finitely many.
Suppose that row $j+1$ contains all of them. As in the first part of the proof of Lemma~\ref{lem:exchange}, the occurrences of $G_B$ and $CG_B$ in row $j+1=E_{t_j}(\text{row }j)$ show that $B$ occurs in row $j$ at positions of both parities. This holds for every $B$. Now take a path with $i_7=3$. By~\eqref{eq:margin} the
block of radius $M$ around $i_j$ fits for $j\ge M+7$, and it is a smooth word by~\eqref{eq:inside}. So the path is hit at all levels $j<n$ except $o(n)$, uniformly in $t$. Each missing level removes at most two pairs $(j,j+1)$. So $S_M\ge n-o(n)$, hence
$C_M(n)\ge n-o(n)$. Since $S_M\le n-1$, $\Gamma=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zeroone}\textup{(b)}]
We are in the situation of Section~\ref{sec:smallest}. Fix a history for which Lemmas~\ref{lem:nofree} and~\ref{lem:violation} hold. Choose $z_0\in Y_0$ with letter $2$ at position $0$. For $j=0,1,\ldots$ choose $t_j$ such that
$z_{j+1}=E_{t_j}z_j$ is in $Y_{j+1}$. This is possible, as noted before~\eqref{eq:both}. So we have one infinite string $t$, and~\eqref{eq:inside} holds.

Let $(i_j)$ be a path in $t$. The points $y_j=S^{i_j}z_j$, $0\le j\le n$, form a thread. Suppose that the path is hit at level $j$ with radius $M$. Then $B=y_j[-M,M]$ occurs in row $j$, and so in $z_j$, at two positions of different parity. By (E2), $z_{j+1}$ contains $E_1(B)$ and $E_2(B)=CE_1(B)$. The
window $y_{j+1}[-M,M]$ lies inside the word produced by $B$: position $0$ of $y_{j+1}$ is in the run that comes from the middle letter of $B$, and the $M$ letters of $B$ on each side produce at least $M$ letters. So
$C(y_{j+1}[-M,M])\in\cL(Y_{j+1})$. Hence, if $j+1$ is not free, it is an $M$-violation.

If the path is hit at both $j$ and $j+1$, then $j+1$ or $j+2$ is not free by Lemma~\ref{lem:nofree}, and is an $M$-violation. So $S_M$ is at most twice the number of $M$-violations in the thread. Let $\eps>0$, and take $R$ and $n_0$ from
Lemma~\ref{lem:violation}. For all $M\ge R$ and $n\ge n_0$, every path satisfies $S_M\le2\eps(n+1)$. Since $\eps$ is arbitrary, this proves (b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chain}]
If $X$ is minimal, every point has dense orbit, and $\Gamma=1$ by Theorem~\ref{thm:zeroone}(a). Now let $\Gamma=1$. By Theorem~\ref{thm:zeroone}(b), every $\Delta$-invariant law lives on points with dense orbit.
If $Y$ is a subsystem with $\Delta Y\subseteq Y$, there is a $\Delta$-invariant law $\lambda$ with $\lambda(Y)=1$. So $Y$ contains a point with dense orbit, and $Y=X$. This is the second implication. The third is
Lemma~\ref{lem:K}. As $\cM$ is not empty, there is a dense orbit. If $\Delta^px=x$, the law with mass $1/p$ at each of $x,\Delta x,\ldots,\Delta^{p-1}x$ is $\Delta$-invariant, so $x$ has dense orbit.
\end{proof}

\begin{remark}
Here is how far $\Gamma=1$ is from minimality, in terms of rows. \emph{$X$ is minimal if and only if for every smooth word $U$ there is an $h_0$ such that $U$ is a factor of $W_h(t)$ for all $h\ge h_0$ and all $t$.} Indeed, each point $x$ contains the row
$W_h(t)$ that comes from a letter $2$ of $\Delta^hx$, for some $t$. Conversely, suppose that for infinitely many $h$ there is a string $t^{(h)}$, which
may depend on $h$, such that $U$ is missing in $W_h(t^{(h)})$. Then limits of these rows, centred at position $i_h$ of a path in $t^{(h)}$
with $i_7=3$, give a point of $X$ without $U$. In contrast, $\Gamma=1$ if and only if every smooth $U$ has $d(U)=1$: it is a factor of all but $o(n)$ of the first $n$ rows, uniformly in $t$. This follows from Theorem~\ref{thm:zeroone} and Lemma~\ref{lem:variational}.
\end{remark}

\section{One marker per scale}

\begin{proof}[Proof of Theorem~\ref{thm:markers}]
\emph{The words $U_h$.} The two outer letters of $U_{j+1}$ are runs of length $1$, and the other runs of $U_{j+1}$ have the lengths given by $U_j$. So $D(U_{j+1})=U_j$ and $D(U_0)$ is empty. Hence all $U_j$ are smooth. If $U_{j+1}$ is a factor of $x\in X$, then all its runs except the outer ones are complete
in $x$, and $U_j$ is a factor of $\Delta x$. In the same way, if $U_{j+1}$ is a factor of $W_{i+1}(t)$, then $U_j$ is a factor of $W_i(t)$. So $b_{U_{j+1}}(n+1)\le b_{U_j}(n)+1$, and $d(U_{j+1})\le d(U_j)$.

\emph{The case $\Gamma=1$.} Then $d(U)=1$ for every smooth $U$, by Theorem~\ref{thm:zeroone}(b) and Lemma~\ref{lem:variational}. So $\lim d(U_h)=1=\Gamma$.

\emph{The case $\Gamma<1$.} Then we are in the situation of Section~\ref{sec:smallest}, by Theorem~\ref{thm:zeroone}(a), and $\Gamma=0$. We use the law $\mu$ and the histories from there. For $h\ge1$ and $i\in\Z$ let $\Phi_h^{(i)}$ be the set of strings $c_1\ldots c_h$ over $\{1,2\}$ for which there is a
$z_0\in Y_i$ such that the points $z_j=E_{c_j}z_{j-1}$, $1\le j\le h$, satisfy $z_j\in Y_{i+j}$. (By compactness, this is a condition on the languages $\cL(Y_i),\ldots,\cL(Y_{i+h})$, so the events $c\in\Phi_h^{(i)}$ are measurable.)

\emph{Claim 1:} $2^{-h}\,\EE|\Phi_h^{(0)}|\to0$ as $h\to\infty$. Take a history for which Lemmas~\ref{lem:nofree} and~\ref{lem:violation} hold, and let $R$ and $n_0$ be given by Lemma~\ref{lem:violation} for $\eps=\frac1{20}$. Let $h\ge n_0$, and let $c\in\Phi_h^{(0)}$ with points $z_0,\ldots,z_h$. They form a thread. The window $z_j[-R,R]$ is
determined by $z_{j-1}[-R,R]$ and $c_j$, and the other value of $c_j$ gives the window $C(z_j[-R,R])$. If $j$ is not free and not an $R$-violation, then $C(z_j[-R,R])\notin\cL(Y_j)$. So $c_j$ is then determined by the history and the window $z_{j-1}[-R,R]$. Hence $c$ is determined by
the window $z_0[-R,R]$, the set $A\subseteq\{1,\ldots,h\}$ of the $R$-violations, and the $c_j$ for $j\in A$ and for free $j$. There are at most $(h+1)/2$ free $j$, and $|A|\le(h+1)/20$. The number of sets $A$ of this size is at most $2^{0.29h+o(h)}$, since the
binary entropy of $\frac1{20}$ is less than $0.29$. So
\[
  |\Phi_h^{(0)}|\le2^{2R+1}\cdot2^{0.29h+o(h)}\cdot2^{(h+1)/20}\cdot2^{(h+1)/2}=2^{2R+1}\cdot 2^{0.84h+o(h)} .
\]
Thus $2^{-h}|\Phi_h^{(0)}|\to0$ almost surely. These numbers are at most $1$, so their expectations tend to $0$.

\emph{Claim 2:} if $U_k\in\cL(Y_k)$, then $\tau_i\tau_{i+1}\ldots\tau_{i+h-1}\in\Phi_h^{(i)}$ whenever $i\ge0$ and $i+h\le k$. Let $y_k\in Y_k$ have $U_k$ as a factor, with the marked letter at position $0$, and put $y_{j}=\Delta y_{j+1}$ for $j=k-1,\ldots,0$. Then $y_j\in Y_j$. Going down step by step, we see that
$U_j$ is a factor of $y_j$ with its marked letter at position $0$: the marked letter of $U_{j+1}$ is in the run that comes from the marked letter of $U_j$. It is the first letter of this run, and its colour is $\tau_j$. So $y_{j+1}=E_{\tau_j}y_j$. The
points $y_i,\ldots,y_{i+h}$ show the claim.

\emph{End of the proof.} Let $h\ge1$ and let $k$ be so large that every string of length $h$ occurs in $\tau_0\ldots\tau_{k-1}$. For a string $c$ of length $h$ let $i(c)$ be the place of such an occurrence. The history is
stationary, so by Claim 2
\[
  \PP(c\in\Phi_h^{(0)})=\PP(c\in\Phi_h^{(i(c))})\ge\PP(U_k\in\cL(Y_k))=\mu(X_{U_k})\ge d(U_k),
\]
where the last step is Lemma~\ref{lem:variational}. Summing over the $2^h$ strings $c$ gives $d(U_k)\le2^{-h}\,\EE|\Phi_h^{(0)}|$. By Claim 1, $d(U_k)\to0=\Gamma$.

\emph{The finite test.} If $\Gamma=1$, then $d(U_h)=1$ for every $h$, so for each $h$ there is an $H\ge2$ with $b_{U_h}(H)\ge\theta H$. This is~\eqref{eq:test}. Conversely, \eqref{eq:test} gives $d(U_h)\ge\theta$ by Lemma~\ref{lem:variational}. If this happens for arbitrarily large $h$, then
$\Gamma=\lim d(U_h)\ge\theta>0$, and $\Gamma=1$ by Theorem~\ref{thm:zeroone}. The last statement follows with Corollary~\ref{cor:chain}.
\end{proof}

\section{Availability and use of AI}\label{sec:avail}
\emph{Availability.} This paper is a rewritten version of a small part of a long note in the author's public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/structure/dekking-zero-one}. Theorems~\ref{thm:zeroone} and~\ref{thm:markers} and Corollary~\ref{cor:chain} are in its first
version (commit \texttt{2245535}, dated 21 December 2026, 01:09 UTC), as Theorems~1 and~2 and Corollary~1.1. The
equivalence (i)$\Leftrightarrow$(iii) of Theorem~\ref{thm:min} was added on the same day (commit \texttt{094b253}, 01:52 UTC), as Theorem~8, and condition (ii) on 23 December 2026
(commit \texttt{04d6636}, 18:45 UTC), in Corollary~8.1. The statements have not changed since. The proofs are presented differently here. The note works with laws on the space of
subsystems; here all laws are on $X$. The note proves Lemma~\ref{lem:nofree} with a rank of words and a theorem on the
phases of expansions; here it follows from Lemma~\ref{lem:prop}. Theorem~\ref{thm:join} and Lemma~\ref{lem:prop} are not in the note. The note
has more: a form of Theorem~\ref{thm:markers} with the rank, a computer-assisted result for radius $M\le4$, a finite form of minimality, and results on complexity.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of this paper
was written mainly by AI tools.

\emph{Checks.} The status paragraphs of the note report the following. Theorems~1 and~2 and Corollary~1.1 of the note were refereed
blind by one independent referee, and the lemma behind Section~\ref{sec:smallest} was refereed blind twice. Theorem~8 was proved in two independent
write-ups, each refereed blind once. No step was found wrong and no gap was found in these results. Corollary~8.1 was proved again and then read line by line by an AI
reader who had not written it. All these referees and readers were AI systems, not people. The proofs in the form given here,
Lemma~\ref{lem:prop} and Theorem~\ref{thm:join} are newer than these checks. A further blind AI referee read the present
text, rebuilt every proof and found no gap in the theorems. The repairs this referee asked for, two of them in the wording of
auxiliary statements, were made.
No person has checked the proofs line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has Lean~4 proofs of the statements of the note, by the
arguments of the note. They cover:
\begin{itemize}
\item Theorem~\ref{thm:min}, (i)$\Leftrightarrow$(iii): \texttt{theorem8} in \path{KolakoskiCore/DZHull.lean};
\item Theorem~\ref{thm:zeroone}: \texttt{theorem1} in \path{KolakoskiCore/DZOne.lean};
\item Corollary~\ref{cor:chain}: \texttt{corollary11} in \path{KolakoskiCore/DZCor.lean}. It also has the translation
from laws on the space of subsystems to $\Delta$-invariant laws;
\item Theorem~\ref{thm:markers}: \texttt{theorem2a} in \path{KolakoskiCore/DZMark.lean};
\item Lemma~\ref{lem:variational}: \texttt{variational} in \path{KolakoskiCore/DZVar.lean}.
\end{itemize}
Not covered are condition (ii) of Theorem~\ref{thm:min}, Lemma~\ref{lem:prop}, Theorem~\ref{thm:join}, and the proofs in the form given here. According
to the records in \path{lean/README.md}, the proofs listed above are checked by Lean's kernel and use only Lean's three
standard axioms. The Lean files were written with AI tools too. A clean rebuild of the whole project has not
been done yet: the files were checked in pieces, with parts of the build reused from earlier runs.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the formal proof, where there is one, and on
the AI referees for the rest. The author's ORCID is
\href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.

\end{document}